\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\DeclareMathOperator{\Id}{Id}

\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spanlin}{span}
\DeclareMathOperator{\spanop}{span}
\newcommand{\id}{I}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\Mod}{\mathrm{Mod}}
\newcommand{\TR}{T_{\mathrm{RH}}}
\newcommand{\VV}{\mathcal V}
\newcommand{\BB}{\mathcal B}
\newcommand{\EA}{\mathcal E_A}
\newcommand{\sa}{\operatorname{Sat}}
\title{Structural Limits of Equational Hilbert-Lattice Theory:\\Three-Variable Nonfinite Axiomatizability,\ Finite Witnesses, and Closed-Sum Obstructions}
\author{Joaquim Reizi Higuchi\\
\small Graduate School, Program in Natural Sciences, The Open University of Japan\\
\small \href{https://orcid.org/0009-0006-1392-3770}{ORCID: 0009-0006-1392-3770}}
\date{24 December 2026 --- integrated manuscript v0.1.1}
\begin{document}
\maketitle
\begin{abstract}
We assemble a coherent account of structural restrictions on the equational theory of Hilbert lattices, centered on the previously proved sharp nonfinite axiomatizability theorem: no finite set of identities valid in an infinite-dimensional real or complex Hilbert lattice entails all its three-variable identities, even when modular three-generated countermodels are required. The proof uses anisotropic finite-dimensional countermodels, rational cyclic rotations, and a Gram-matrix transfer for prescribed identities. To delimit what this assertion says about genuine Hilbert models, we first distinguish finite and infinite-dimensional closed sums, scalar changes, and finite-dimensional witnesses for specified projection-partition cores. A signed-event theorem gives a finite compression under a precise cross-component condition, and a ternary term exhibits an intrinsically infinite-dimensional obstruction when that condition fails. We also compare the nonfinite ternary theorem with the previously established unbounded-arity hierarchy and its relative obstruction after imposing natural Hilbert-valid families. Finally, a different ternary identity holds on the finite-perturbation saturations of all two-generated Hilbert sublattices and fails in the ambient infinite-dimensional lattices over both fields. These results distinguish model classes, witness scope and variable bounds; they do not assert a new general decision or enumerability theorem, or a complete set of Hilbert lattice identities.
\end{abstract}
\noindent\textbf{Keywords:} Hilbert lattice; orthomodular lattice; equational theory; finite basis; variable hierarchy; finite witness; closed sum.\\
\textbf{MSC 2020:} 03G12, 06C15, 08B05, 46C05.
\tableofcontents
\section{Introduction: identities, dimensions and scope}
Since Birkhoff and von Neumann \cite{bvn}, the lattice of closed linear subspaces of a Hilbert space has served as an orthomodular model of quantum propositions. Its equational theory differs from stronger questions about embeddings of specified finite lattices or posets, and from the theory of arbitrary orthomodular lattices. Harding and Wang's survey \cite{HW} organizes the distinct questions. The present work concerns only structural results on Hilbert lattice identities and their witnesses; it does not address the general existence of embeddings into complete OMLs or the free-OML questions.

Our organizing principle is to separate the following phenomena before comparing their conclusions:
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}>{\raggedright\arraybackslash}p{.30\textwidth}@{}}
\toprule
Question & Established structural result & Essential limitation\\ \midrule
Scalar and dimension & Closed-subspace models transfer by orthogonal scalar extension/restriction and reducing subspaces & Finite models cannot account for every infinite-dimensional failure\\
Finite witnesses & Explicit finite witness for each fixed partition-core depth and certain signed-event terms & Not a witness theorem for arbitrary lattice terms\\
Finite axiomatization & A tail of ternary Hilbert-valid identities defeats every prescribed finite valid set & Countermodels are finite-dimensional anisotropic spaces over nonclassical fields, not necessarily finite lattices\\
Relative arity & Critical fans defeat uniformly arity-bounded additional identities even with natural families & Separating fan identities have growing arity; this is a distinct obstruction\\
Finite perturbations & A ternary law on saturations of two-generator Hilbert sublattices & The ambient infinite-dimensional Hilbert lattice fails that law\\
\bottomrule
\end{tabular}
\end{center}

The central theorem and its published proof are from \cite{src-main}. The finite core result is extracted from \cite{src-core}, restricted here to the finite witness theorem. The closed-sum results are from \cite{src-rows}; the relative arity theorem from \cite{src-relative}, which invokes the previously established critical fans \cite{main-critical}. The finite-perturbation results are from \cite{src-perturb}. These are separate constructions with a shared structural question, not additional independent discovery claims. The structural scalar and two-generator facts below use the elementary operations already underlying \cite[Proposition~6.3, Remarks~7.1--7.2]{main-three} and the realification step in \cite[Theorem~1]{src-rows}. Proofs of the prior nonfinite-axiomatizability and finite-witness statements are retained with their original hypotheses and notation localized by section. No new decision-theoretic reductions are developed.

\section{Conventions and basic structural comparisons}\label{sec:base}
Write $\LL(H)$ for the closed subspaces of a real or complex Hilbert space $H$ (also denoted $C(H)$ in the arity literature), with meet the intersection, join the closed linear span, complement $U^\perp$, and bounds $0,H$. An identity $s=t$ is an equation between finite terms in this signature, universally quantified over their variables. An inequality is shorthand for $s\wedge t=s$. A bounded ortholattice embedding preserves the two bounds and all three operations, not just orthogonal sums. Subspaces of a finite-dimensional nondegenerate anisotropic bilinear space will also be written $\LL(K^D)$, with algebraic joins; the field and the geometry are specified explicitly in that part.

\subsection{Real and complex closed-subspace models}
The two elementary maps used for scalar comparison preserve the full bounded ortholattice operations. For a real Hilbert space $E$, complexification sends a closed real subspace $U$ to $U+iU$ inside $E_{\mathbb C}$. Closed intersections, joins and complements are preserved, since real and imaginary components belong to the same respective real subspaces. Conversely a complex Hilbert space $F$, regarded as a real space with scalar product $\operatorname{Re}\langle\cdot,\cdot\rangle$, retains every complex closed subspace as a real one. On these complex subspaces real orthogonality equals complex orthogonality by testing against both $v$ and $iv$; a sum or intersection of complex-linear subspaces remains complex-linear, and closure has the same topology. Both maps preserve bounds and are injective. Consequently, for finite $d\ge1$,
\[
 \Id(\LL(\RR^{2d}))\subseteq\Id(\LL(\CC^d))
 \subseteq\Id(\LL(\RR^d)).
\]
These inclusions do not assert equality at fixed finite dimension. They imply equality of the intersections over all positive finite dimensions for the two fields. In infinite dimension, complexification and realification preserve infinite Hilbert dimension, so at a fixed infinite Hilbert dimension the two theories coincide. Thus the pure finitary bounded-ortholattice signature alone cannot separate the real and complex infinite-dimensional theories at the same Hilbert dimension.

For completeness, the usual reducing-subspace observation also removes dependence on infinite Hilbert dimension. Suppose an identity fails at a finite valuation in $\LL(H)$. Choose a vector on which the two orthogonal projections onto the evaluated terms differ. The closed span of all words in the finitely many input orthogonal projections applied to that vector is a nonzero separable subspace reducing each projection. On its orthogonal decomposition with the complement, input subspaces, and every term constructed from them, are block diagonal. Intersections, orthocomplements and closed joins are coordinatewise. Hence the witness to failure persists on the reducing subspace. A finite-dimensional or separable such valuation can itself be placed on an orthogonal summand of any infinite-dimensional Hilbert space over the same field and extended by an arbitrary valuation on the complement; term values there are again coordinatewise. This is the argument of \cite[Remark~7.1]{main-three}. Together the observations show that all nonzero infinite-dimensional real and complex Hilbert spaces share the same identities. No equality between the finite-dimensional theories at an individual fixed $d$ follows from that argument.

\subsection{Finite-dimensional modularity is not infinite-dimensional validity}
Finite-dimensional Hilbert lattices are modular. For example, the bounded identity
\[
  x\vee(y\wedge(x\vee z))=(x\vee y)\wedge(x\vee z)
\]
holds for algebraic subspace joins. The distinction between algebraic and closed sums in infinite dimension invalidates the modular identity in infinite-dimensional Hilbert lattices, as in the detailed closed-sum witness below. Hence the infinite-dimensional theory is a proper subset of the intersection of the identity theories of all finite-dimensional Hilbert lattices, not equal to it. The dimension dependence within complex finite-dimensional spaces itself is a distinct classical result: Dunn--Hagge--Moss--Wang \cite{dunn} distinguish successive powers-of-two dimensions, and Hagge \cite{hagge} establishes that the complex finite-dimensional equational theory determines the dimension. These literature statements are cited, not reproved here.

\subsection{The two-generator boundary}
For any two closed subspaces $P,Q$, the four mutually orthogonal signed intersections $P^\epsilon\cap Q^\eta$ (
$\epsilon,\eta\in\{+,-\}$, with negative sign taking the orthocomplement) reduce both orthogonal projections. Their complement $G$ reduces both as well. On each of the first four summands the projections are Boolean bounds. On $G$, if it is nonzero, the four signed restrictions are distinct nonzero proper subspaces, any two distinct ones meet in zero and join to $G$. Thus the generated algebra on that summand is the six-element height-two lattice $\mathrm{MO}_2$. Every term is evaluated coordinatewise. This decomposition, which is proved in \cite[Proposition~6.3]{main-three} and used again in the finite-perturbation theorem below, gives at most $2^4\cdot6=96$ semantic classes for binary terms, with the four Boolean evaluations and one $\mathrm{MO}_2$ evaluation sufficient and realized in an infinite-dimensional Hilbert space. In particular the two-generated subalgebras are modular. The precise structural three-generator result of \cite[Corollaries~1.2--1.3]{main-three} says that a separable infinite-dimensional complex Hilbert lattice has a three-generated subortholattice with exactly its equational theory, and no two-generated subortholattice has that theory. This cited result concerns a subalgebra of the actual Hilbert lattice; the three-generated countermodels in the central theorem are a different, nonclassical construction.

\part{Finite witnesses and the closed-join boundary}
We first isolate a family for which exact finite-dimensional witness preservation is available, and then a broader but explicitly restricted class of signed-event terms. This sets the geometric boundary for the later transfer proof: closed joins must not be tacitly replaced by algebraic sums.
\section{Partition constraints and reducing cores}\label{core:sec:cores}
In this section and the finite-witness theorem that follows, Hilbert spaces are complex and nonzero unless explicitly stated otherwise. Write $\LL(\HH)$ for the orthomodular lattice of closed subspaces of $\HH$, with $0=\{0\}$, $1=\HH$, meet given by intersection, join by closed linear span, and orthocomplement taken in $\HH$. A \emph{pure term} uses only $0,1,\wedge,\vee,{}^\perp$. Fix $\HH_\infty=\ell^2(\N;\C)$.

A finite hypergraph is a pair $G=(V,E)$ with finite $V$ and $E\subseteq 2^V$. We allow isolated vertices and empty edges to simplify boundary cases. We include here only the structural finite-witness statement for these particular partition cores.

\begin{definition}
A \emph{partition representation} of $G$ assigns an orthogonal projection $P_v$ on a nonzero Hilbert space to each $v\in V$, such that for every $e\in E$ the projections $P_v$, $v\in e$, are pairwise orthogonal and $\sum_{v\in e}P_v=\id$. We call $G$ \emph{representable} if such an assignment exists.
\end{definition}
No rank or nonzero condition is imposed on individual $P_v$. In particular an empty edge prevents representability. For finite families of projections the partition condition agrees with the partition-of-unity convention of \cite[Definition~7]{core-Fritz2021}.

Let $p_v$ be a subspace variable for $v\in V$. For every ordered pair of distinct vertices in a common edge, set
\begin{equation}\label{core:eq:kernelterm}
 K_{v,w}=p_w^\perp\vee(p_w\wedge p_v^\perp).
\end{equation}
Define the terms
\begin{align}
D_0^G&=\bigwedge_{e\in E}\left[
 \left(\bigvee_{v\in e}p_v\right)\wedge
 \bigwedge_{\substack{v,w\in e\\v\ne w}}K_{v,w}\right],\label{core:eq:initial}\\
D_{n+1}^G&=D_n^G\wedge\bigwedge_{v\in V}
 \left[(D_n^G\wedge p_v)\vee(D_n^G\wedge p_v^\perp)\right].\label{core:eq:recursion}
\end{align}
Empty meets and joins mean $1$ and $0$, respectively. Fix any ordering and parenthesization of the finite operations. We omit the superscript $G$ when the input is fixed.

For a valuation, denote the projection onto $p_v$ by $P_v$. The notation $D_n(P)$ means the closed subspace obtained by evaluating the term; it does not denote a polynomial in the projections.

\begin{lemma}\label{core:lem:kernel}
For any Hilbert valuation, $K_{v,w}(P)=\ker(P_vP_w)$.
\end{lemma}
\begin{proof}
Decompose $x=(\id-P_w)x+P_wx$. The first summand belongs to $p_w^\perp$; the condition $P_vP_wx=0$ is exactly that the second belongs to $p_w\cap p_v^\perp$. These two closed summands are orthogonal, so their sum is closed and equals the join in \eqref{core:eq:kernelterm}.
\end{proof}

\begin{lemma}[Local partition relations]\label{core:lem:relations}
If $x\in D_0(P)$, then for every edge $e$,
\begin{equation}\label{core:eq:localrelations}
P_vP_wx=0\quad(v\ne w\in e),\qquad
\sum_{v\in e}P_vx=x.
\end{equation}
Conversely, any vector satisfying \eqref{core:eq:localrelations} for all edges belongs to $D_0(P)$.
\end{lemma}
\begin{proof}
The cross-product equations follow from Lemma~\ref{core:lem:kernel}. For the sum equation put $z=x-\sum_{w\in e}P_wx$. For each $v\in e$, idempotence and the ordered cross-product equations give $P_vz=0$. Also $x$ and all $P_wx$ belong to the edge's closed join. Thus $z$ both belongs to and is orthogonal to that join, whence $z=0$. This handles closed joins without assuming that an algebraic sum of subspaces is closed. Conversely the sum equation places $x$ in the edge join, and the cross-product equations place it in all the kernel terms. For an empty edge the sum equation is $x=0$, as required.
\end{proof}

\begin{lemma}[Projection words]\label{core:lem:words}
The spaces $D_n(P)$ decrease with $n$. If $x\in D_n(P)$, then every product of at most $j$ input projections sends $x$ into $D_{n-j}(P)$, for $0\le j\le n$. More precisely, if $P_w$ denotes the product of the projections in a word $w$ (and $P_\varnothing=\id$), then
\begin{equation}\label{core:eq:local-all}
 x\in D_n(P)
 \quad\Longleftrightarrow\quad
 P_wx\in D_0(P)\text{ for every word }w\text{ of length at most }n.
\end{equation}
In a partition representation, $D_n(P)=\HH$ for every $n$.
\end{lemma}
\begin{proof}
For any closed subspace $S$, the spaces $S\cap p_v$ and $S\cap p_v^\perp$ are orthogonal. Their sum is closed; the orthogonal decomposition of a vector in their join is $P_vx+(\id-P_v)x$. Thus $x\in D_{k+1}(P)$ implies that both these vectors lie in $D_k(P)$. Conversely, if $x,P_vx\in D_k(P)$ for all $v$, then $x-P_vx$ lies in $D_k(P)$ and in $p_v^\perp$, while $P_vx\in D_k(P)\cap p_v$. This puts $x$ in all splitting factors of \eqref{core:eq:recursion}. Hence $x\in D_{k+1}(P)$ if and only if $x,P_vx\in D_k(P)$ for all $v$ (with $x\in D_k(P)$ also required when $V$ is empty). Induction gives \eqref{core:eq:local-all} and the word statement. If $D_0=\HH$, the recursion leaves $\HH$ unchanged.
\end{proof}

\begin{lemma}[Reduction to the fixed infinite space]\label{core:lem:separable}
Every representable finite hypergraph has a partition representation on $\HH_\infty$. Every finite-dimensional nonzero evaluation of a pure term induces a nonzero evaluation on $\HH_\infty$.
\end{lemma}
\begin{proof}
For the representation assertion (cf.~\cite[Lemma~15]{core-Fritz2021}), choose a nonzero vector and take the closed span of all words in the finitely many projections applied to it. This is a nonzero separable subspace invariant under each self-adjoint projection, hence reducing. Restrict to it and then take countably many orthogonal copies. The resulting space is separable and infinite-dimensional. All partition relations persist.

For the second assertion take the countable orthogonal amplification of the entire valuation. Orthocomplements, intersections and finite closed joins of block-diagonal subspaces are computed componentwise. The assertion follows by induction on the term.
\end{proof}

\section{Finite-dimensional witnesses and moment matrices}\label{core:sec:finite}
Let $m=|V|$ and set
\begin{equation}\label{core:eq:bound}
 B(G,n)=\sum_{j=0}^{n+1}m^j,\qquad 0^0=1.
\end{equation}
Call a word \emph{admissible} if successive letters are distinct and never belong to a common edge. Write $b(G,n)$ for the number of admissible words of length at most $n+1$, including the empty word.

\begin{theorem}[Finite witnesses]\label{core:thm:finite}
If $\xi$ is a nonzero vector in a Hilbert evaluation of $D_n^G$, there is an evaluation in $\LL(\C^d)$, with $1\le d\le b(G,n)\le B(G,n)$, that preserves $\xi$ and all its projection-word vectors of length at most $n+1$ up to an isometry of their spans. In particular the new evaluation of $D_n^G$ is nonzero.
\end{theorem}
\begin{proof}
Let $W_j=\spanlin\{P_w\xi: |w|\le j\}$; thus $W_n\subseteq D_0(P)$ by \eqref{core:eq:local-all} and linearity. Put $W=W_{n+1}$ and let $Q_v$ be the orthogonal projection in $W$ onto $U_v=P_vW_n$. For $y\in W_n$, one has $P_vy\in U_v$ and $y-P_vy\perp U_v$, so
\begin{equation}\label{core:eq:agreement}
 Q_vy=P_vy\qquad(y\in W_n).
\end{equation}
For $v\ne u$ in a common edge and $y\in W_n$, $P_vP_uy=0$ by Lemma~\ref{core:lem:relations}; consequently $Q_uy=P_uy$ is orthogonal to $\ran P_v$, and hence to $U_v$. This gives $Q_vQ_uy=0$. The sum relation on $W_n$ is preserved by \eqref{core:eq:agreement}; thus $W_n\subseteq D_0(Q)$. Again by \eqref{core:eq:agreement}, induction on word length gives $Q_w\xi=P_w\xi$ for $|w|\le n+1$. Equation \eqref{core:eq:local-all} now yields $\xi\in D_n(Q)$.

To count the spanning vectors of $W$, adjacent repeated letters can be deleted by idempotence. A pair of distinct successive letters from a common edge annihilates the vector produced by the suffix after that pair: this suffix has length at most $n-1$ and its vector belongs to $W_n$. The entire word vector is then zero. Thus the admissible words span $W$. In particular, if $m\ge1$, the estimate
\[
 b(G,n)\le 1+\sum_{j=1}^{n+1}m(m-1)^{j-1}
\]
follows by counting words without immediate repetitions. For $m=0$ only the empty word contributes.
\end{proof}
\noindent The compressed evaluation need not satisfy the partition relations on the whole space $W$; the proof establishes them on $W_n$, which suffices for the stated depth witness.

\section{Rows of subspaces}
Work over $\R$ or $\C$. In the lattice of closed subspaces of a Hilbert space, a meet is intersection, a join is the \emph{closed} sum, and a complement is orthogonal complement. Consider a term
\[
 T=\bigwedge_{r}\,\bigvee_{i\in r} E_i,\qquad
 E_i=\bigwedge_{\ell\in S_i}\ell,
\]
where each literal is $X$ or $X^\perp$. Events are occurrences: repeated expressions in different rows still have different indices, but every variable receives a single common assignment. Unary operations in this display are just their sole arguments. Events containing both signs of a variable are zero and can be removed; an empty resulting row gives a zero term. Assume the remaining rows are nonempty. An assignment with $T\ne0$ is called a witness.

Two distinct events \emph{conflict} when their literal lists contain opposite signs of at least one variable. Such events necessarily denote orthogonal subspaces. All other pairs are \emph{allowed}; under a particular assignment an allowed pair may still be orthogonal. Within each row form the undirected graph of allowed pairs, and call its connected components the \emph{row components}. Different components in the same row are completely conflicting. A \emph{clashing row} has only singleton components.

We use the signed-event encoding appearing, for example, in Higuchi~\cite[\S2]{rows-fields}. In particular, to construct an assignment it suffices to give one vector per event, orthogonal on all conflicting pairs, whose sum on each row is the same nonzero $b$. Set each variable to the span of all vectors at positive occurrences. Every negative-occurrence vector is perpendicular to this span, and each event therefore contains its prescribed vector. This argument does not require distinct variables for different conflicts. For a finite model one may work directly in the span of the finitely many marks; their dimension bounds are sufficient. Finite witnesses extend to infinite Hilbert spaces by adjoining an orthogonal summand and using block-diagonal variable assignments.

\section{Finite compression with several nonorthogonal rows}
For components $C,D$ from different rows let $A(C,D)$ be the bipartite graph on $C\sqcup D$ with an edge at every allowed cross pair. Isolated vertices are retained.
\begin{theorem}\label{rows:main}
Suppose for any two nonsingleton components $C,D$ from different rows that $A(C,D)$ has at most one connected component containing an edge. If $T$ has a witness on a Hilbert space, it has a witness in dimension at most its number $n$ of events, over the same field.
\end{theorem}
\begin{proof}
It suffices to prove the real case: realifying a complex witness preserves meets, closed sums and orthogonal complements (test against both $x$ and $ix$ in a complex subspace), and complexifying a finite real witness preserves them again.

Choose a unit vector $b$ in the value of the term, and let $U_i$ denote the actual event spaces. Put $U_C=\overline{\sum_{i\in C}U_i}$ and $b_C=P_{U_C}b$ for each component. In each row these component spaces are mutually orthogonal and contain $b$ in their sum, so $\sum_{C\subseteq r} b_C=b$. Set $W=\spanop(b,\{b_C\})$. For row $r$, write $P_C=P_{U_C}$ and $P_{r,0}=I-\sum_{C\subseteq r}P_C$. The finite-dimensional space
\[
 W_r=P_{r,0}W\ \oplus\!\bigoplus_{C\subseteq r}P_C W
\]
contains $W$ and reduces each $P_C$ of its own row. All $W_r$ are taken in the original Hilbert space. Project finite-sum approximants to $b_C$ into $W_r$. Since a sum of linear subspaces in finite dimension is closed, there exist
\[
 y_i\in P_{W_r}U_i\quad(i\in C),\qquad \sum_{i\in C}y_i=b_C.
\]
Moreover $y_i\in U_C$, by commutation of $P_{W_r}$ with $P_C$. For singleton components take $y_i=b_{\{i\}}$. Every conflict with a singleton mark is already satisfied: that mark belongs to $W$ and to the perpendicular of the conflicting old event. Conflicts between distinct components of one row are also satisfied.

We correct the remaining pairings. Construct a symmetric $n\times n$ matrix $H_0$ killing each component indicator $\mathbf1_C$. In a diagonal block $C\times C$, set the off-diagonal conflict entries to $-\ip{y_i}{y_j}$ and every other off-diagonal entry to zero; choose the diagonal for zero row sums. Between different same-row components, or across components when one is a singleton, take the zero block. In a cross block $C\times D$ still untreated, prescribe $-\ip{y_i}{y_j}$ on all conflicts. The free entries are exactly the edges of $A(C,D)$; we need row and column sums zero. For an isolated row vertex $i$, $U_i\perp U_D$ and $b_D\in W_r$, so $\ip{y_i}{b_D}=0$ and its fully prescribed row is balanced. The same holds for isolated columns.

The total of the remaining row demands equals that of the remaining column demands: each prescribed entry was counted once on either side, and isolates have zero residual demand. When there is a nontrivial allowed component it is connected by hypothesis. On any connected bipartite graph arbitrary \emph{signed} edge entries realize prescribed row and column totals with equal sums. Indeed choose a spanning tree and eliminate leaves, assigning the lone edge the remaining demand and subtracting that value at its neighbor. With no allowed edges all demands already vanish. Complete the opposite matrix block by transpose. This gives $H_0\mathbf1_C=0$ for every $C$.

Let $L$ be block diagonal with the ordinary graph Laplacian of each connected within-row allowed graph, singleton block zero. Every conflict off the diagonal has $L_{ij}=0$. Its kernel is precisely $K=\spanop\{\mathbf1_C\}$. The symmetric $H_0$ kills $K$, so $H_0+\lambda L$ is positive semidefinite for sufficiently large $\lambda$, being nonnegative on $K^\perp$ and zero on $K$. Realize this matrix as the Gram matrix of vectors $z_i$ in a fresh space perpendicular to all the $W_r$. Its kernel gives $\sum_{i\in C}z_i=0$. Consequently $w_i=y_i+z_i$ are orthogonal at every conflict and retain each component sum $b_C$. The common row sum is $b$. Rechoose the variables in the span of these $n$ marks as above, proving the bound.
\end{proof}

\paragraph{The local balance requirement.}
More generally, for fixed preliminary marks the cross-block correction exists precisely when each connected part of $A(C,D)$, with left vertices $I$ and right vertices $J$, satisfies
\begin{equation}\label{rows:local}
 \left\langle\sum_{i\in I}y_i,b_D\right\rangle
   =\left\langle b_C,\sum_{j\in J}y_j\right\rangle .
\end{equation}
Indeed these are equality of residual row and column demands on that part: terms from $I\times J$ cancel in their difference and no allowed edge leaves the part. The tree argument proves sufficiency. This is an exact criterion for \emph{this correction with these marks}; we do not assert that the graph condition of Theorem~\ref{rows:main} is necessary for an individual term to have a finite witness.

\section{Sharpness with two nonclashing rows}
\begin{corollary}
If all but at most one row are clashing, an infinite-dimensional witness implies a finite witness. Two nonclashing rows can force infinite dimension.
\end{corollary}
\begin{proof}
The positive assertion is immediate from Theorem~\ref{rows:main}. For sharpness take
\[
 T_2=C\wedge X^\perp\wedge\big((X\wedge C)\vee Y\big)
               \wedge (Y^\perp\vee C^\perp).
\]
Two singleton rows are clashing; the other two rows have two nonconflicting events apiece. In finite dimension $b\in T_2$ gives $b=x+y$ with $x\in X\cap C$, $y\in Y$. Since $b\in C$, $y\in Y\cap C$. But $b\perp X$ and $b\perp Y\cap C$, so $b=0$.

For the other direction adapt the standard modular-law example as presented by Sun~\cite[\S1.1]{rows-sun}. On $\ell^2\oplus\ell^2$ put $X=\ell^2\oplus0$, $C=\ell^2\oplus\spanop(h)$, $h=(1/n)_{n\ge1}$ and $Y=\operatorname{graph}(D)$ for $D e_n=e_n/n$. The range of $D$ is dense but omits every nonzero multiple of $h$, and $D$ is injective. Thus $X\subseteq C$, $X\vee Y=\ell^2\oplus\ell^2$, and $Y\cap C=0$. The nonzero vector $(0,h)$ is in $T_2$.
\end{proof}
In fact the imbalance is forced in every witnessing assignment. Label the two nonsingleton rows $(A,B)=(X\cap C,Y)$ and $(P,Q)=(Y^\perp,C^\perp)$. Each is a single component with output $b$, so $W=W_r=\spanop(b)$ in the proof of Theorem~\ref{rows:main}. Since $A,Q\perp b$, the two pairs of preliminary marks are necessarily $(0,b)$ and $(b,0)$. The allowed cross graph consists of the two independent edges $A$--$P$ and $B$--$Q$. For the two parts the differences of the sides of~\eqref{rows:local} are $-\|b\|^2$ and $+\|b\|^2$: total balance holds, but the local equations fail.
\paragraph{Minimum rows and events.}
Grouping $C\wedge X^\perp$ into a single literal-list event displays $T_2$ with three rows and five event occurrences. Both counts are minimal for requiring infinite dimension. For just two rows, a compatible pair of events, one from each, admits a one-dimensional Boolean assignment satisfying both literal lists. If no such pair exists, the two closed row spans are orthogonal. One row is easier still. With at most four events, two nonclashing rows would already consume all events and leave only the two-row case; otherwise Theorem~\ref{rows:main} applies.

\paragraph{Conflict edges, variables and literals.}
Four distinct conflict edges are also necessary. If the hypothesis of Theorem~\ref{rows:main} fails, select allowed edges $(a,p),(b,q)$ in two distinct nontrivial components of an allowed bipartite cross graph. Then $(a,q),(b,p)$ conflict. If at most one further conflict edge exists, a conflict-free choice of one event from every row can be made, except when two other singleton rows conflict, in which case the term is zero. Indeed a further edge touching either selected row is avoided by one of the two disjoint displayed pairs (an intra-row edge does not constrain a choice); if it is entirely outside, its endpoints can be avoided unless they are in different singleton rows. A conflict-free choice has a one-dimensional Boolean model.

At least three two-sided variables are necessary. For two subspace variables the four joint sign intersections $X^{\pm}\cap Y^{\pm}$ (all four sign combinations) are mutually orthogonal reducing subspaces on each of which the variables are Boolean. On the orthogonal remainder, if nonzero, all four sign intersections vanish. Consequently the four signed variable subspaces there are four distinct intermediate elements, any two distinct ones meeting in zero and joining to the whole remainder. Their six-element lattice is realized by two distinct nonperpendicular real lines in a plane. A nonzero term in at most two variables thus has a finite witness. Any variable occurring only with one sign can be set to the extreme value making that literal the whole space; this can only enlarge the term, and a finite witness for the simplified term lifts with that same extreme assignment. Simplify the constants. If an infinite-only term used at most six literal occurrences, it would therefore retain at least three variables on both signs, necessarily once per sign. This permits at most three distinct conflict edges, a contradiction. In its three-row parse $T_2$ attains all these minima: four conflict edges, three variables, and seven literal occurrences.

\section{Mutual escape of summands}
The two oblique rows in $T_2$ force more than the absence of a finite model. Fix any witnessing assignment and a unit $b\in T_2$. For $\epsilon,\eta>0$ let $L_1(\epsilon)$ be the infimum of $\max(\|x\|,\|y\|)$ over $x\in X\cap C$, $y\in Y$ with $\|b-x-y\|\le\epsilon$. Define $L_2(\eta)$ analogously using $p\in Y^\perp$, $q\in C^\perp$. Positive tolerances admit such approximants.
\begin{theorem}\label{rows:escape}
For every such assignment,
\[
 \epsilon L_2(\eta)+\eta L_1(\epsilon)\ \ge\ 1-\min(\epsilon,\eta).
\]
Neither row admits an exact algebraic decomposition of $b$. For any $\alpha>0$ there is a single witnessing assignment for which, as the errors decrease to zero,
\[
 L_1(\epsilon)\asymp\epsilon^{-\alpha},\qquad
 L_2(\eta)\asymp\eta^{-1/\alpha},
\]
where the comparison constants may depend on $\alpha$.
\end{theorem}
\begin{proof}
Put $a=x+y$, $a'=p+q$. Since $x\perp q$ and $y\perp p$,
\[
 \ip{b}{p}-\ip{x}{b}=\ip{b-a}{p}+\ip{x}{a'-b}.
\]
Here $x,q\perp b$, and $|1-\ip{b}{p}|\le\eta$. Thus $1-\eta\le\epsilon\|p\|+\eta\|x\|$. Interchanging the two allowed pairs gives $1-\epsilon\le\epsilon\|q\|+\eta\|y\|$ (use absolute values or real parts over $\C$). Take the independent infima. If one sum were exact, the pointwise inequalities with its error zero and the other error tending to zero would contradict $\|b\|=1$.

Use the graph construction above with $D e_n=n^{-(1+\alpha)}e_n$ and $h_n=c n^{-3/2}$, normalized to $\|h\|=1$. Then $h\notin\operatorname{ran}D$ because $\sum_{n\ge1} n^{2\alpha-1}=\infty$. Use $b=(0,h)$. For the first row take $v=D^{-1}h_{\le N}$, $x=(-v,0)$, $y=(v,Dv)$. The error is $O(1/N)$ and the maximum norm $O(N^\alpha)$ by summation of $n^{2\alpha-1}$. For the second row put $z=h_{>N}/\|h_{>N}\|^2$, $p=(-Dz,z)$, $q=(0,h-z)$. Then $p\in Y^\perp$ and $q\in C^\perp$ since $\ip{h}{z}=1$. As $\|h_{>N}\|\asymp N^{-1}$, the error is $\|Dz\|=O(N^{-\alpha})$ and the maximum norm $O(N)$. These estimates give $L_1(\epsilon)\le A\epsilon^{-\alpha}$ and $L_2(\eta)\le B\eta^{-1/\alpha}$ for small arguments. In the general inequality set $\eta=(4B\epsilon)^\alpha$ to obtain $L_1(\epsilon)\ge 1/(2\eta)$ for sufficiently small $\epsilon$. Conversely $\epsilon=(4A\eta)^{1/\alpha}$ gives $L_2(\eta)\ge1/(2\epsilon)$.
\end{proof}

\part{No finite valid basis for all ternary identities}
The following is the complete previously published central proof \cite{src-main}, with the original dimension estimate unchanged. The field level condition concerns a finite-dimensional standard dot space over a nonclassical field, not a Hilbert space. The finite Gram witness lemma genuinely relies on algebraic joins in that countermodel setting; the Hilbert validity direction is separate. In particular it makes no finite-countermodel assertion within the class of classical Hilbert lattices themselves.
\section{Statement and comparison}
Use the signature $(0,1,\wedge,\vee,{}^\perp)$. For a field $K$ of characteristic zero let $s(K)$ denote the least number of squares summing to $-1$, or infinity if none. For the standard dot product on $K^D$, set $q(v)=v\cdot v$; this is a field element, not a positive real norm. If $s(K)>D-1$, the form is anisotropic, by dividing an alleged nonzero isotropic relation by one nonzero coordinate squared. Every subspace then has a nondegenerate restriction and an orthogonal complement which splits it as a direct summand. The complete subspace lattice $\LL(K^D)$ is a bounded modular ortholattice.
\begin{theorem}\label{main:main}
There is a computable sequence $(e_h)$ of three-variable identities valid in all real and complex Hilbert subspace lattices. For each infinite-dimensional real or complex Hilbert space $H$ and finite $\Delta\subseteq\Id(\LL(H))$, for all sufficiently large $h$ there is a three-generated modular ortholattice $M_h$ with $M_h\models\Delta$ and $M_h\not\models e_h$. It can be chosen inside a finite-dimensional standard dot space over a finitely generated extension of $\QQ$, so is countable, and equality of terms at its three generators is decidable.
\end{theorem}
This is not merely the absence of a finite basis for the full equational theory. The critical height-three examples of \cite[Cor.~1.2(a)]{main-critical} already give that weaker conclusion by increasing the number of variables. Those examples have all proper bounded subortholattices embeddable; one cannot infer failure of a three-variable law in them when more than three generators are necessary. The three-variable translation of \cite{main-three} is a reduction of validity in a fixed Hilbert lattice; its published reflection theorem alone does not transfer a nonclassical countermodel. Our countermodels are modular and can be restricted to the three named generators. The cyclic law used below is of Godowski type \cite{main-mep}, not the spoke-deletion identity of \cite{main-critical}. No claim is made about strong bases of non-equational rules, about finite underlying lattices, or about the enumerability of the theory.

\section{High-level transfer for prescribed identities}
\begin{lemma}\label{main:transfer}
For each finite $\Delta$ as in Theorem~\ref{main:main} there is an effectively findable integer $C\ge1$ such that for $D\ge1$, $k=2^{\lceil\log_2D\rceil}$, and $s(K)>Ck$ one has $\LL(K^D)\models\Delta$.
\end{lemma}
\begin{proof}
For $a=b$ in $\Delta$ put $t=(a\vee b)\wedge(a\wedge b)^\perp$ and move complements to the leaves by De Morgan. In an orthomodular lattice $a\ne b$ iff $t\ne0$, by comparing $a\wedge b$ and $a\vee b$. Let $h$ be the number of occurrences (nodes) of the resulting tree. A nonzero root vector in a finite-dimensional subspace evaluation of $t$ has a vector witness at every node: at meets use the same vector in both children, at joins split as a sum, at zero leaves use zero, and enforce orthogonality of every pair of opposite-sign leaves for each variable. Conversely, assign a variable the span of its positive occurrences. These orthogonality constraints put all negative occurrences into the corresponding orthogonal complement. Induction up the tree recovers root membership. This equivalence uses algebraic joins only in finite dimensions; no closed Hilbert join in the infinite-dimensional model is asserted to be an algebraic sum.

Use an abstract symmetric $h\times h$ Gram matrix $G$. Impose each of the preceding vector linear equations as a column equation, all opposite-pair zero entries, and $wG_{rr}=1$ with a new scalar $w$ and root index $r$. Write $J$ for the ideal of these rational equations. In a real positive semidefinite Gram representation a putative vector difference with zero Gram column is orthogonal to its own span and hence is zero. All nonempty principal minors $M_I$ of $G$ are required nonnegative. The system has no real solution: otherwise realize its PSD Gram matrix in finite real dimension to refute $a=b$. For complex $H$, complexify the real finite evaluation; intersections, spans and orthogonal complements are preserved. Evaluate on an orthogonal summand of $H$ (with complementary coordinates arbitrary); finite evaluations persist as one component of a product evaluation. This contradicts validity.

The preordering Positivstellensatz \cite{main-stengle} now gives a rational certificate
\[
 -1=j+\sum_S \sigma_S\prod_{I\in S}M_I,\qquad j\in J,
\]
with each $\sigma_S$ a sum of rational polynomial squares. Over $\QQ$, if the preordering modulo $J$ were proper it would lie in a prime cone; pass to its ordered residue field and then a real closure. Completeness of real closed fields would yield a real solution of the original finite rational system. Thus the certificate has rational coefficients, and enumeration finds one on the validity promise. Let $C\ge1$ bound the total count of individual squares in each certificate; take the maximum over the finite list.

Suppose the identity fails over $K^D$. Its actual witness Gram satisfies $J$, since the nonzero root has nonzero squared length by anisotropy. A dependent Gram minor is zero. For independent columns, unnormalized Gram--Schmidt expresses the minor as a product of represented squared lengths, by a triangular basis change of determinant one. Each pivot is nonzero by anisotropy; Euclidean square roots are not needed. Every such length is a sum of at most $D\le k$ squares. The nonzero represented values of $k\langle1\rangle$ form a multiplicative group for dyadic $k$, by Pfister's theorem \cite{main-pfister}. Every nonzero individual square times the indicated minor product is therefore a sum of $k$ squares, and zero causes no difficulty. Evaluation of the certificate expresses $-1$ as a sum of at most $Ck$ squares, a contradiction.
\end{proof}

\section{A field with a closed tangent walk and large level}
Fix $h\ge1$, $n=2^h+1$, and consider
\[
 F=\QQ(t_1,\dots,t_n),\qquad P=\prod_{i=1}^n(1+t_i^2),\qquad
 Q=(P-1)/P,\qquad K=F(z),\quad z^2=-Q .
\]
In any ordering of $F$, $Q>0$, so this is a quadratic field extension. The $n+1$ parameters $\lambda_i=t_i$ for $i\le n$, $\lambda_{n+1}=z$, obey
\begin{equation}\label{main:product}
 \prod_{j=1}^{n+1}(1+\lambda_j^2)=1 .
\end{equation}
The field is not formally real: expanding \eqref{main:product} and cancelling the empty product gives a sum of squares equal to zero containing the nonzero term $t_1^2$. Divide the other terms by $t_1^2$ to represent $-1$.
\begin{lemma}\label{main:level}
The level of $K$ is at least $2^h=n-1$.
\end{lemma}
\begin{proof}
First $Q$ is not a sum of fewer than $n$ squares in $F$. Substitute $t_i=T x_i$ in the Laurent series field $\RR(x_1,\dots,x_n)((T))$, an injective substitution (nonzero homogeneous parts remain nonzero). The leading coefficient of $Q$ at exponent $2$ is $\sum x_i^2$. Since the residue field is formally real, the valuation of a nonzero sum of squares is the minimum valuation among its nonzero squared summands. In a representation of $Q$ all representing functions must therefore have valuation at least one, and their coefficients of $T$ would represent $\sum x_i^2$ by fewer than $n$ rational squares. This contradicts Cassels \cite[Thm.~3]{main-cassels}: over the real coefficient field the generic sum of $n$ independent squares does not have a representation by $n-1$ squares in the rational function field.

If instead $-1=\sum_{j=1}^r(a_j+b_jz)^2$ in $K$, then comparison of constant components yields
\[
 Q=\frac{1+\sum a_j^2}{\sum b_j^2}.
\]
At least one $b_j$ is nonzero since $F$ is formally real, and the denominator is nonzero. For $r\le2^h-1$, both numerator and denominator are values of the $2^h$-square Pfister form. Their ratio would represent $Q$ by $2^h<n$ squares, impossible.
\end{proof}

\section{The unconditional cycle and its counterexample}
For subspaces let $U\to V=U^\perp\vee(U\wedge V)$. With $L=2(n+1)$ and subscripts modulo $L$, use the ordinary equation corresponding to
\begin{equation}\label{main:cycle}
 \bigwedge_{i=0}^{L-1}(V_{i+1}\to V_i)\ \le\ V_0\to V_1,
 \qquad \text{where }s\le t\text{ abbreviates }s\wedge t=s .
\end{equation}
This cyclic consequence is valid in real and complex Hilbert lattices: $w\in U\to V$ means $P_Uw\in V$, because the sum $U^\perp+(U\cap V)$ is orthogonal and closed. On the left of \eqref{main:cycle}, $P_{i+1}w=P_{V_{i+1}\cap V_i}w$, so $P_iw-P_{i+1}w\perp P_{i+1}w$. The real norms $\|P_iw\|$ decrease round a cycle, hence are all equal and $P_iw=P_{i+1}w$ throughout. This implies the right side.

In $K^2$ set $J(x,y)=(-y,x)$, and start at $x_0=(1,0)$. For each $\lambda_j$ perform two successive steps $x'=(I+\lambda_j J)x$ and $x''=(I-\lambda_j J)x'$. Each increment is orthogonal to its starting vector. The pair multiplies the starting vector by $1+\lambda_j^2$. Thus \eqref{main:product} says $x_L=x_0$. Work in $K^3=Kw\perp K^2$ with $q(w)=1$. For large $h$ this space is anisotropic by Lemma~\ref{main:level}. Define
\[
 u_i=w+x_i,\qquad a_i=\frac{u_i}{1+q(x_i)},\qquad
 V_i=Ku_i+Ku_{i+1}.
\]
Because $x_i\cdot x_{i+1}=q(x_i)$, direct multiplication gives $w\cdot a_i=q(a_i)$ and $a_i\cdot a_{i+1}=q(a_{i+1})$. It follows that $w-a_i$ is orthogonal to both spanning vectors of $V_i$, so $P_{V_i}w=a_i$. Every forward conjunct in \eqref{main:cycle} contains $w$, as $a_{i+1}\in V_i$. However the first three $u_i$ have rows
\[
 (1,1,0),\quad(1,1,t_1),\quad(1,1+t_1^2,0);
\]
their determinant is $-t_1^3\ne0$. Thus $a_0\notin V_1$ and the reverse arrow fails on $w$. This is failure of an actual equation, not a ring sentence encoded only under frame assumptions.

\section{Constant-variable storage of the entire cycle}
The length-$L$ counterexample alone does not beat the linear threshold of Lemma~\ref{main:transfer} if all positions are packed as distinct variables. Instead store its $2L$ scalar coordinates in a rectangular graph. Put
\[
 m=\lceil\sqrt{2L}\rceil,\qquad d=2m+3 .
\]
Use an arena $X=K^d$ and a second copy $Y$ in the orthogonal sum $K^{2d}$. The first three coordinate lines in $X$ are the $w,x,y$ axes of the preceding construction; the next two disjoint groups of $m$ coordinates span blocks $U,V$. Assume the ambient form is anisotropic, as will hold for our final $h$. The six input subspaces in the witnessing assignment are:
\begin{enumerate}
\item $X$;
\item the graph $G_I$ of the coordinate identification $X\to Y$;
\item the graph $G_S$ of a cyclic permutation of the $d$ coordinates $X\to Y$;
\item the first coordinate line $E_0$;
\item the line $N$ of the vector in $X$ with all coordinates equal to one;
\item the graph $G_M\le X$ of an $m\times m$ matrix $M:U\to V$.
\end{enumerate}
The entries of $M$ are the coordinates of the $L$ vectors $x_i$ in fixed row-major order, padded by zeros. No extra input stores the individual $t_i$ or any auxiliary vector.

All the following are ordinary lattice terms when expanded. Put $Y=X^\perp$ and set
\[
 \mathrm{For}_G(B)=((G\wedge(B\vee Y))\vee X)\wedge Y,
 \quad
 \mathrm{Back}_G(C)=((G\wedge(C\vee X))\vee Y)\wedge X.
\]
On the witnessing graphs these give direct and inverse images: for example intersecting $G$ with $B+Y$ restricts the input to $B$ and joining with $X$ before meeting $Y$ extracts its output. Iterate $\mathrm{Back}_{G_I}\circ\mathrm{For}_{G_S}$ from $E_0$ to obtain every coordinate line in $X$. Let $p_D(Z)=D\wedge(D^\perp\vee Z)$; over a finite-dimensional anisotropic dot space this is the image under orthogonal projection onto $D$. For two coordinate lines $K b_i,K b_j$ of $X$, projecting $N$ onto their plane extracts $K(b_i+b_j)$. Taking its relative orthogonal complement in the same plane gives $K(b_i-b_j)$.

For a cell of $M$ of value $\rho$, input axis $u$ and output axis $v$, compute
\[
 p_{Ku\vee Kv}\big(G_M\wedge(Ku\vee V)\big)=K(u+\rho v).
\]
Here $V$ is the join of the known output axes. On pairwise distinct coordinate axes $u,t,y$, joining $K(u+\rho y)$ with $K(u-t)$ and intersecting with $Kt\vee Ky$ gives $K(t+\rho y)$. Similarly joining with $K(y-t)$ and intersecting with $Ku\vee Kt$ changes the coefficient axis, yielding $K(u+\rho t)$; this also works for $\rho=0$. Transport the two recorded coordinates $p_i,q_i$ for each $x_i$ onto the reserved pairs $b_0,b_1$ and $b_0,b_2$. The required line is
\[
 K(b_0+p_i b_1+q_i b_2)=
 \big(K(b_0+p_i b_1)\vee Kb_2\big)\wedge
 \big(K(b_0+q_i b_2)\vee Kb_1\big).
\]
The join of consecutive such lines gives precisely $V_i$. Make these substitutions in \eqref{main:cycle} to obtain a six-variable identity $g_h$. Under arbitrary Hilbert evaluations the substituted expressions need not implement coordinates, shifts or graphs: unconditional validity of \eqref{main:cycle} suffices. At the displayed witnessing assignment they implement the actual planes with their correct orientations, so $g_h$ fails in $\LL(K^{2d})$. In particular a field equation has not been treated as a lattice identity merely by assuming that arbitrary variables form a coordinate frame.

\section{Three variables and the dimension budget}
For clarity we record the finite version of the syntax of \cite[Secs.~3--5]{main-three}. For parameters $X,G,D_0$ put $Y=X^\perp$ and use $I^+=\mathrm{For}_G$, $I^-=\mathrm{Back}_G$ as above. Define
\[
 J(C)=X\wedge I^-(Y\wedge C^\perp)^\perp,\qquad
 \alpha(B)=J(I^+(B)).
\]
In a finite-dimensional anisotropic dot space, when $G$ is the graph of an invertible linear map $T:X\to Y$, these compute $I^+=T$, $I^-=T^{-1}$ on subspaces of the indicated axes, $J=T^*$ and $\alpha=T^*T$. Indeed $I^-(Y\wedge C^\perp)$ is the orthogonal complement of $T^*(C)$ inside $X$, and taking its relative orthogonal complement recovers $T^*(C)$. Set
\begin{align*}
 B_0=C_0&=D_0\wedge X,&
 C_{i+1}&=C_i\vee\alpha(C_i),\qquad B_{i+1}=C_{i+1}\wedge C_i^\perp,\\
 \ell_i(F)&=p_{B_{i-1}}(\alpha(F))\quad(i\ge1),&
 U_i&=B_i\wedge I^-\big((D_0\wedge Y)\wedge I^+(B_i)\big),\\
 R_i&=B_0\wedge(\ell_1\circ\cdots\circ\ell_i)(U_i). &&
\end{align*}
For $i=0$ take the empty composition. In a source term with variables indexed starting at zero, replace variable $i$ by $R_i$, replace $1$ by $B_0$, replace each complement by relative complement in $B_0$, and keep meets, joins and zero. Denote this translation by $\tau$. On every Hilbert assignment it evaluates the original term in $\LL(B_0)$ at subspaces of $B_0$, by induction. In particular $e_h=\tau(g_h)$ is Hilbert-valid, since the cyclic law and its substitutions were valid in every Hilbert space, including the zero space.

Here is the finite failure transfer, with no countable coordinates required. Suppose the $r$ source variables are subspaces $A_i$ in a standard space $Z$ of dimension $d_s$. For our construction $r=6$ and $d_s=2d$. In two copies of $Z^r$ as $X,Y$ take the truncated forward shift $S$ along the $r$ blocks and $T=I+S/2$. It is invertible by the terminating geometric sum. Let $E_i$ be block $i$, $W_0=\bigoplus_i e_i A_i$, with $e_i:Z\to E_i$ the standard isometry. Take $G=\operatorname{graph}(T)$, $D_0=E_0\oplus T(W_0)$ in $X\perp Y$. Now
\[
 T^*T=I+(S+S^*)/2+S^*S/4 .
\]
The only possible next block in $T^*T(E_0+\cdots+E_i)$ is $E_{i+1}$; for $i<r-1$ its forward coefficient on $E_i$ is $1/2$, so the sum with the old prefix equals the whole next prefix. Thus $C_i=E_0+\cdots+E_i$ and $B_i=E_i$. Invertibility of $T$ gives $T^{-1}(T(W_0)\cap T(E_i))=e_i A_i$. The projection of $T^*T(e_iV')$ onto block $i-1$ is $e_{i-1}V'$ because the backward coefficient is $1/2$, including at the last block. Hence $R_i=e_0 A_i$. The source failure is reproduced in $B_0$, by the three designated variables, in ambient dimension
\begin{equation}\label{main:budget}
 D=2r d_s=24d=24\big(2\lceil\sqrt{4(n+1)}\rceil+3\big).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{main:main}]
Fix $\Delta$ and its $C$ from Lemma~\ref{main:transfer}. Since $n=2^h+1$, the right side of \eqref{main:budget} is $O(\sqrt n)$, and for all sufficiently large $h$ we have
\[
 s(K)\ge n-1>C\,2^{\lceil\log_2D\rceil}.
\]
The ambient space and all its coordinate subspaces are anisotropic. The ambient lattice satisfies $\Delta$ but refutes $e_h$ by the constructed triple. Its subortholattice $M_h$ generated by that triple retains both facts, and inherits modularity. The sequence of ordinary identities $e_h$ is computable from the syntax: cell locations and all shift lengths depend on $h$ only. To implement the witness field one uses rational functions in $n$ variables and the quadratic relation $z^2=-Q$. Nonzero pairs $a+bz$ have nonzero field norm $a^2+Qb^2$ by formal reality and positivity of $Q$. RREF over this effective field computes bases, intersections, spans, orthogonal complements, and equality of term values at the triple. The constant $C$ need not be known to generate $e_h$ and can be found on the stated validity promise. This procedure does not recognize the promise.
\end{proof}

\begin{corollary}
For the common equational theory of infinite-dimensional real and complex Hilbert lattices, the least number of variables at which finite equational axiomatization by identities valid in that theory of all consequences in that many variables fails is three.
\end{corollary}
\begin{proof}
By \cite[Prop.~6.3 and Rem.~7.2]{main-three}, equivalence of two terms in two variables is detected by their values on four Boolean evaluations and one distinguished pair in the six-element $\mathrm{MO}_2$. This holds over either scalar field. Thus there are at most $2^4\cdot6=96$ semantic classes of binary terms. Choose a term representative for each; add the finite identities identifying each variable and nullary symbol with its representative and the result of each basic operation on representatives with its representative. These identities are Hilbert-valid. Structural induction reduces every binary term to its representative, proving all valid binary identities from a finite list. This does not assert finite axiomatization of identities with more variables. Theorem~\ref{main:main} proves the sharp obstruction at three.
\end{proof}

\paragraph{Scope and provenance.}
A single three-variable Hilbert-valid law separating a non-Hilbert orthomodular lattice was already exhibited by Godowski and Greechie \cite{main-gg}. The assertion here quantifies over \emph{every} fixed finite set of Hilbert-valid axioms and provides modular countermodels for a tail of one explicit ternary family. We do not claim priority for the cycle laws, rational sums-of-squares theory, Positivstellensatz, the earlier variable hierarchy, or the original Hilbert three-variable translation. The argument is mathematical; it has not been formally verified in Lean. The included symbolic controls test finite examples of the cycle and storage arithmetic and do not replace the infinite family proof.

\part{Relative arity and finite perturbations}
Critical fans provide a separate growing-variable hierarchy, not a replacement proof of the fixed three-variable nonfinite result. Their relative obstruction after imposing specified natural families is retained with the fan theorem as a cited dependency. The finite-perturbation theorem addresses a different restricted subalgebra of a classical Hilbert lattice.
\section{The relative obstruction}
Fix an infinite-dimensional complex Hilbert space $\HH$, and set $\VV=\operatorname{HSP}(C(\HH))$ in the signature $(\wedge,\vee,{}',0,1)$ of bounded ortholattices. The same statements hold for real $\HH$. An inequality $a\le b$ stands for $a\wedge b=a$. A strong family of real-Hilbert-space-valued states consists of maps $s$ into real Hilbert spaces with $\|s(1)\|=1$, orthogonality and additivity on orthogonal pairs, and a member with $\|s(a)\|=1$, $\|s(b)\|<1$ for each $a\not\le b$ \cite[Defs.~8.1, 8.3]{main-mep}. Let $\TR$ be the set of \emph{all} identities valid on all OMLs admitting such a family. Define
\[
 \BB=\Mod\bigl(\mathrm{OML}+\text{all }n\mathrm{OA}+\text{all }n\mathrm{Go}
                   +\text{all MGEs}+\TR\bigr).
\]
Here $\VV\subseteq\BB$: unit vectors $v$ supply the vector states $U\mapsto P_Uv$ (use the underlying real space in the complex case) and scalar states $U\mapsto\|P_Uv\|^2$. For $U\not\subseteq W$ choose $v$ in $U\setminus W$. The standard geometry and scalar-state equations are sound \cite[\S\S3,7]{main-mep}.
\begin{theorem}\label{relative:main}
For every set $S\subseteq\Id(C(\HH))$ of finite uniform variable bound, $\VV\subsetneq\BB\cap\Mod(S)$. There are finite simple OML witnesses of height three.
\end{theorem}
The base $\BB$ already includes unbounded-arity families. The additional set $S$ need not be finite, and term depth is unrestricted.

\section{Witnesses and state schemes}
We use the critical fans $F_r$ of \cite[Thm.~1.1, Cor.~1.2, Thm.~6.1]{main-critical}. For every $r\ge2$, the $10r+12$ element $F_r$ has generator number $r+1$, satisfies every standard $n\mathrm{OA}$, and admits strong two-valued states. Every proper bounded subortholattice embeds in $C(\HH)$. Thus any tuple of length at most $r$ evaluates terms as in a subalgebra of $C(\HH)$; $F_r$ satisfies all $\le r$-variable identities of $C(\HH)$. Nevertheless it violates the following $r+1$-variable identity valid in all classical Hilbert lattices \cite[Lem.~2.2, Thm.~1.1(ii)]{main-critical}:
\begin{align}
 X_i&=K_i'\wedge(K_i\vee X_{i-1}),\qquad N=\bigvee_{i=1}^r K_i,\nonumber\\
 \Phi_r:\quad X_0&\le X_r\vee\bigl((X_0\vee X_r)\wedge N\bigr).\label{relative:phi}
\end{align}
The $X_i$ for $i\ge1$ abbreviate terms.
\begin{proof}[Proof of Theorem~\ref{relative:main}]
Choose $r$ at least $2$ and the variable bound of $S$. For each binary state $m$ put $s_m(a)=m(a)e$ with $e$ a fixed real unit vector. For orthogonal $a,b$, scalar additivity and the binary range preclude $m(a)=m(b)=1$, so $s_m(a)\perp s_m(b)$ and their sum is $s_m(a\vee b)$. A directed nonorder has a binary state with values $(1,0)$; the vector states are therefore strong and $F_r\models\TR$. The strong scalar states give all MGEs and Godowski identities \cite[\S3]{main-mep}. By the cited fan results $F_r\in\BB\cap\Mod(S)$ while $F_r\not\models\Phi_r$. This distinguishes equational varieties, not just embedding classes.
\end{proof}

By \cite[Thm.~8.5]{main-mep}, $\TR$ includes the three named schemes $E_n,E_n^*,E_n'$. To read their orthogonality-guarded presentations as identities, replace each $a_i$ successively by
\[
 A_i=a_i\wedge\Big(\bigvee_{j<i}A_j\Big)',\qquad
 B_i=b_i\wedge A_i',\qquad R=z\wedge\Big(\bigvee_iA_i\Big)'.
\]
Here $B_i$ replaces $b_i$, $R$ replaces the additional variable $z$ when present, and the empty join is $0$. The $A_i$ are pairwise orthogonal, each $A_i\perp B_i$, and $R\perp\bigvee_i A_i$. All tuples already satisfying the guards are fixed. Thus the substitution covers exactly the admissible tuples, without extra variables. The same recursion over earlier neighbors of each variable implements a finite graph of orthogonality hypotheses, for example the balanced rows of an MGE.

\section{A conditional separation of natural families}
The conventional classification \cite[Table~I]{relative-graph} distinguishes geometric $n\mathrm{OA}$ and $\EA$ laws from Godowski, Mayet--Godowski and vector-state equations. Mayet--Godowski includes Godowski, and $\EA$ includes the $n\mathrm{OA}$ laws \cite[\S\S3,7]{main-mep}. Write $\BB_0$ for the base obtained by replacing $\TR$ in $\BB$ by the three named $E$ schemes; $\VV\subseteq\BB\subseteq\BB_0$.
\begin{corollary}
Suppose $\VV=\BB_0\cap\Mod(\mathcal R)$ for a family $\mathcal R$ of Hilbert-valid identities. For every $r\ge2$ some actual member of $\mathcal R$ fails in $F_r$, and every such member has more than $r$ variables. Adding successive members of a suitable sequence from $\mathcal R$ yields a strictly decreasing chain of subvarieties of $\BB$.
\end{corollary}
\begin{proof}
Each $F_r$ lies in $\BB$ but fails $\Phi_r$. If all members of $\mathcal R$ held in $F_r$, it would lie in $\VV$, a contradiction. No Hilbert-valid equation of at most $r$ variables fails there. Start with a failed member at $r=2$. Having chosen $e_1,\ldots,e_j$, choose a larger fan index exceeding all their arities. Its fan satisfies $\BB$ and all the preceding equations but fails some $e_{j+1}$. This gives strictness at each step.
\end{proof}
In the standard state-supported reading, put $\mathcal R=\EA$. Completeness would force finite all-$n\mathrm{OA}$ countermodels to $\EA$ at arbitrarily large minimal failure arity. If no finite all-$n\mathrm{OA}$ lattice fails $\EA$, this list is incomplete. Conversely, excluding all critical fans would not suffice to prove completeness. The example compared in \cite[Thm.~7.3]{main-mep} is equivalent to $3\mathrm{OA}$ and cannot exclude a fan.

If a broader reading of Mayet's $E$ includes additional complex-valid equations, put any unaccounted-for equations into $\mathcal R$ as well. Then the failing member may be geometric \emph{or} one of those additional equations. If the extra equations follow over $\BB$ from a bounded-variable set of Hilbert-valid identities, all sufficiently large fans satisfy them and the geometric conclusion follows again. The theorem for the three named schemes is not a proof that every equation in \cite{relative-mayet} belongs to $\TR$.

\section{The modular shadow of the fan identities}
Put $L_r=B_r$ and $L_{i-1}=B_{i-1}\wedge(K_i\vee L_i)$ backwards for $i=r,\ldots,1$. Consider
\[
 G_r:\quad [\,K_i\perp B_i\ (1\le i\le r)\,]\quad\Longrightarrow\quad
 L_0\le B_r\vee\bigl((B_0\vee B_r)\wedge N\bigr).
\]
\begin{proposition}
The underlying positive inequality, with all hypotheses removed, holds in every modular lattice. Over OMLs the guarded $G_r$ is equivalent to $\Phi_r$.
\end{proposition}
\begin{proof}
Put $W=B_0\vee B_r$. By nesting, $L_0\le W$ and $L_0\le N\vee B_r$. Modularity gives $W\wedge(N\vee B_r)=B_r\vee(W\wedge N)$ since $B_r\le W$.

Assume $\Phi_r$ and the guards, and set $X_0=L_0$. If $X_{i-1}\le L_{i-1}$ then $K_i\vee X_{i-1}\le K_i\vee L_i$. Since $L_i\le B_i\perp K_i$, orthogonal cancellation gives $K_i'\wedge(K_i\vee L_i)=L_i$, whence $X_i\le L_i$. Thus $X_r\le B_r$, giving $G_r$ by monotonicity. Conversely substitute $B_i=X_i$ for all $i$ into $G_r$. The guards hold. Orthomodular decomposition of $K_i\vee X_{i-1}$ above $K_i$ gives $X_{i-1}\le K_i\vee X_i$. Descending induction yields $L_i=X_i$, proving \eqref{relative:phi}.
\end{proof}
Under the guards, every left-hand join is orthogonal. A vector there thus splits as $v_{i-1}=k_i+v_i$ with $k_i\in K_i$ and $v_i\in L_i$. The displacement $v_0-v_r$ belongs to both algebraic sums $B_0+B_r$ and $\sum_i K_i$. This proves the Hilbert conclusion without assuming modularity of the infinite-dimensional closed-subspace lattice. If a particular $G_r$ could be derived from the precise $\EA$ scheme, $F_r$ would separate $\EA$ from $n\mathrm{OA}$. An additive proof alone is not that derivation.

\paragraph{Scope.} The fans, identities $\Phi_r$, strong binary states, and all-$n\mathrm{OA}$ verification are from \cite{main-critical}. The relative obstruction, conditional separation and guarded modular normal form explain their implications for natural families. No fan is shown here to satisfy the whole geometric family; the five-family completeness question remains open.

\section{A crossing term and a modular flag}\label{perturb:sec:crossing}
Let $\mathcal L(H)$ be the bounded ortholattice of closed linear subspaces of a real or complex Hilbert space $H$; join means closed span. Write $P_U$ for the orthogonal projection onto $U$. The term $\pi_U(V)=U\wedge(U^\perp\vee V)$ is $\overline{P_U(V)}$, since $U^\perp+V=U^\perp+P_U(V)$ algebraically. For three closed subspaces $R,A,B$, put
\[
   X=\pi_R\pi_A(R^\perp),\qquad Y=\pi_R\pi_B(R^\perp),\qquad Z=\pi_R(A).
\]
Composition is from right to left. For example, $X$ is the closure of the range of $P_R P_A(I-P_R)$: continuity means that taking the intermediate closure does not change the final closure. In particular $X\le Z$. Our identity is
\begin{equation}\tag{CF}\label{perturb:CF}
     (X\vee Y)\wedge Z=X\vee(Y\wedge Z).
\end{equation}
A sufficient condition for \eqref{perturb:CF} is that $X+Y$ be closed. Indeed the algebraic modular law gives $(X+Y)\cap Z=X+(Y\cap Z)$ and the left side is closed.

Call $U,V$ \emph{commensurate}, written $U\sim V$, when their intersection has finite codimension in each. For $M\subseteq\mathcal L(H)$ define
\[
    \sa(M)=\{U\in\mathcal L(H):U\sim V\text{ for some }V\in M\}.
\]
The finite codimensions need not be uniformly bounded. We first show that \eqref{perturb:CF} holds on the whole of $\sa(M)$ when $M$ is generated by two subspaces. We then recover arbitrary nested flags from the same crossing terms and exhibit an explicit failure.

\section{Finite-perturbation saturation}
\begin{lemma}\label{perturb:congruence}
Commensurability is a bounded ortholattice congruence on $\mathcal L(H)$. The saturation of any subortholattice is a subortholattice.
\end{lemma}
\begin{proof}
For transitivity, if $U\sim V\sim W$, then $U\cap V\cap W$ has finite codimension in both $U\cap V$ and $V\cap W$, hence in $U$ and $W$. Reflexivity and symmetry are immediate. Intersecting $U\sim V$ with a fixed closed subspace preserves equivalence, since the resulting quotients embed in $U/(U\cap V)$ and $V/(U\cap V)$. For orthocomplement, put $K=U\cap V$ and write $U=K\oplus U_0$, $V=K\oplus V_0$, with $U_0,V_0\subseteq K^\perp$ finite dimensional. Then $U+V=K\oplus(U_0+V_0)$ is closed and contains $U,V$ with finite codimension. Consequently $(U+V)^\perp=U^\perp\cap V^\perp$ has finite codimension in both orthocomplements. De Morgan's laws give preservation of closed joins. The last assertion follows.
\end{proof}

\begin{theorem}\label{perturb:main}
For any two closed subspaces $P,Q$ of $H$, the whole algebra $\sa(\langle P,Q\rangle)$ satisfies \eqref{perturb:CF}. So does every subortholattice of an arbitrary direct product of such algebras.
\end{theorem}
\begin{proof}
Write $P^+=P$, $P^-=P^\perp$, and similarly for $Q$. Decompose $H$ into the four mutually orthogonal signed intersections $P^\epsilon\cap Q^\eta$ and the orthogonal complement $G$ of their sum. Each summand reduces both projections. On the first four summands both projections are scalar bounds. On $G$ all four signed intersections vanish, and all four joins of a signed $P$ and a signed $Q$ are $G$, by De Morgan. If $G\ne0$, the four signed restrictions are distinct, nonzero and proper: a bound or a coincidence contradicts these meet and join statements. Thus they form, together with the bounds, the six-element height-two ortholattice $\mathrm{MO}_2$. Atoms here refer to this local lattice, not to Hilbert-space lines.

Let $M=\langle P,Q\rangle$. Every member of $M$ evaluates coordinatewise on these reducing summands: intersections and complements do, hence so do closed joins. For $R_0,A_0,B_0\in M$, let $X_0,Y_0$ be their crossing terms. On every scalar summand both vanish. On $G$, if $R_0$ restricts to a bound they again vanish. Otherwise the restriction of $R_0$ is a local $\mathrm{MO}_2$ atom. Both crossing terms belong to that local algebra and lie below the atom, so each is either zero or that atom. Globally, either one of $X_0,Y_0$ is zero or the two coincide.

Given arbitrary $R,A,B\in\sa(M)$ choose $R_0,A_0,B_0\in M$ commensurate with them. Lemma~\ref{perturb:congruence} gives $X\sim X_0$ and $Y\sim Y_0$. If either old crossing is zero then one of $X,Y$ is finite dimensional; otherwise $X\sim Y$. In both cases $X+Y$ is closed, in the latter by the finite-dimensional difference decomposition in that lemma. Section~\ref{perturb:sec:crossing} now proves \eqref{perturb:CF}. Identities pass to products and subalgebras.
\end{proof}

\begin{corollary}\label{perturb:small}
Suppose a triple is an orthogonal sum of reducing blocks on each of which at least one mark has finite rank or finite corank. Its entire generated subortholattice satisfies \eqref{perturb:CF}, even if the choice of mark varies by block.
\end{corollary}
\begin{proof}
On each block the specified mark is commensurate to $0$ or $1$. All three marks there belong to the saturation of the subortholattice generated by the other two. The algebra generated by the orthogonal sum embeds coordinatewise into the product: intersections and complements of orthogonal sums are coordinatewise, and therefore so are closed joins. Apply Theorem~\ref{perturb:main}.
\end{proof}

\section{Recovering every nested flag}
\begin{proposition}\label{perturb:flag}
Given any closed subspaces $X_0\le Z_0$ and $Y_0$ of a Hilbert space $K$, there is a triple on $K\oplus K$ whose terms $X,Y,Z$ equal $X_0,Y_0,Z_0$ in the first copy.
\end{proposition}
\begin{proof}
Let $R=K\oplus0$. Write $E,F,T$ for the projections onto $X_0,Y_0,Z_0\ominus X_0$ in $K$, so $ET=TE=0$. Take $A,B$ with projections
\[
  P_A=\begin{pmatrix}T+E/2&E/2\\ E/2&E/2\end{pmatrix},\qquad
  P_B=\tfrac12\begin{pmatrix}F&F\\ F&F\end{pmatrix}.
\]
The first projects onto the orthogonal sum of $(Z_0\ominus X_0)\oplus0$ and the diagonal of $X_0$; the second projects onto the diagonal of $Y_0$. Acting on the second copy and projecting back to the first yields exactly $X_0$ and $Y_0$. The first-coordinate image of $A$ is $(Z_0\ominus X_0)+X_0=Z_0$. All three images are closed.
\end{proof}

Take the bilateral flag of \cite[Theorem~1(2), proof on p.~2]{perturb-matching}. In $K=\ell^2(\mathbb Z;\mathbb F)$ over $\mathbb F=\mathbb R$ or $\mathbb C$, let $X_0$ impose equal coordinates on pairs $(2n,2n+1)$ and $Y_0$ on pairs $(2n-1,2n)$. Set $Z_0=X_0\oplus\operatorname{span}\{e_0-e_1\}$. A vector in $X_0^\perp\cap Y_0^\perp$ alternates across every edge and vanishes by square summability. Thus $X_0\vee Y_0=K$. A vector in $Y_0\cap Z_0$ has constant coordinates on each of the two infinite half-chains obtained by removing the edge $(0,1)$; it too vanishes. Hence the left and right sides of \eqref{perturb:CF} at the triple in Proposition~\ref{perturb:flag} are $Z_0$ and $X_0$ in the first copy. They differ by a line.

The matrices $E,F$ average the indicated disjoint pairs. On the sole exceptional $X_0$-pair, $T$ is $\tfrac12\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$ and is zero elsewhere. Thus the exceptional pair in the upper left block $T+E/2$ has diagonal $3/4$ and off-diagonal $-1/4$. Every other nonzero entry contributed by $E/2,F/2$ is $1/4$. The three projections, including $P_R$, have at most four nonzeros per column in one standard basis, with joint alphabet $\{0,1,-1/4,1/4,3/4\}$.

\section{The published matching triple}
Before removal of fixed points, the construction of \cite[Theorem~1]{perturb-matching} consists of finite permutation sectors and one bilateral sector with marks $X_0,Y_0,Z_0$ as above. Each finite sector satisfies Corollary~\ref{perturb:small}. On the bilateral sector, $Z_0\sim X_0$, so all three marks belong to $\sa(\langle X_0,Y_0\rangle)$. The final removal of fixed points in \cite[p.~2]{perturb-matching} tensors each old involution with the swap of two sheets. On the even and odd sheet spaces this gives the original involution and its negative, respectively. Their averaging projections give the original three marks and their simultaneous three complements, both within the same saturations. In particular, \eqref{perturb:CF} holds for \emph{all} substitutions in the generated algebra, over either field.

Let $\mathcal V_{\mathbb F}$ be the variety generated by the lattice of closed subspaces of separable infinite-dimensional $\mathbb F$-Hilbert space. The bilateral lift shows that \eqref{perturb:CF} fails in that lattice, hence at the free generators of the relatively free three-generator algebra of $\mathcal V_{\mathbb F}$. The matching algebra cannot even contain an isomorphic copy as a bounded subortholattice: identities pass to subalgebras and are invariant under abstract isomorphism. This conclusion concerns the algebra, not just the three distinguished marks.

The scoped detection results of \cite{perturb-matching}, including the failure of modularity on its bilateral sector, are unaffected. Its Proposition~3 used a different identity for an earlier packing construction; that identity already fails on its seven-point sector. The four-sparse chart above is a witness against \eqref{perturb:CF}, not a proposed relatively free triple. The general existence problem remains open.

\section{Conclusions and limits}
The sharp ternary nonfinite-axiomatizability theorem concerns consequences of arbitrary finite sets of Hilbert-valid identities; it neither asserts that the countermodels are finite as sets nor claims a finite classical Hilbert countermodel for an arbitrary failed infinite-dimensional identity. The growing-arity critical fans are finite as sets but do not by themselves separate bounded three-variable consequences; the relative natural-family theorem makes a distinct statement under explicit validity hypotheses. The finite core and signed-event witness theorems apply at stated depths and under stated graph conditions. Closed joins can prevent finite witnesses altogether. Finite perturbations of a two-generated sublattice exhibit a further identity that the ambient Hilbert lattice violates. The complete description of Hilbert lattice identities and the general decision and enumeration questions are not resolved by these results.

The concerns of the Problems 1--2 completion manuscript \cite{p12} and the Problem 8 weak-embedding manuscript \cite{p8} are different: the commensurability congruence is used here only to derive the finite-perturbation identity, not to reprove principal nonembedding quotients; the partition-core finite witness theorem concerns membership in a particular closed-subspace term, not injectivity or faithful weak embedding of a source poset. These distinctions prevent counting the same theorem as multiple independent general solutions.

\section*{Provenance}
This synthesis incorporates previously published mathematical results with their scopes indicated by the source citations. The original central proof used finite symbolic controls only for example checks. An unchanged copy of its original control script accompanies the manuscript for reproducibility; neither that script nor any previous limited formal checks are a formal proof of the whole synthesis. The presentation does not claim new priority or completed external peer review.

\end{document}